\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in,top=.88in,bottom=.90in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{204D62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A linear order bound for the online Ohba conjecture}]{hyperref}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\paint}{\chi_{\mathrm P}}
\newcommand{\choice}{\operatorname{ch}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{\bfseries A linear order bound for the online Ohba conjecture}
\author{\small Proposed proof for Proofs and People}
\date{\small December 2, 2026}
\begin{document}
\maketitle
\begin{abstract}
Carraher, Loeb, Mahoney, Puleo, Tsai and West asked whether there is an absolute constant \(c>1\) for which every graph on at most \(c\chi(G)\) vertices has paint number \(\chi(G)\). We give a deterministic strategy for Painter with \(c=9/8\). The strategy reserves one round for each nonsingleton colour class and uses geometrically increasing vertex weights in rounds when no singleton is marked. Ranking the vertices left over from a reserved round allows both kinds of rounds to be paid for out of the same token supply. As a consequence, the maximum number of universal vertices that must be added to an \(n\)-vertex graph to make its paint number equal its chromatic number is \(\Theta(n)\).
\end{abstract}

\section{The problem and its history}

In the painting game, each vertex of a finite simple graph starts with \(k\) tokens. In each round Lister marks a nonempty set of uncoloured vertices and removes a token from each of them. Painter assigns the round's colour to an independent subset of the marked vertices. A vertex may be coloured on its last token. Lister wins if a vertex finishes a round uncoloured with no tokens left. The \emph{paint number} \(\paint(G)\) is the least \(k\) for which Painter can colour the whole graph against every play by Lister.

A list assignment can be presented to Painter one colour at a time by marking all remaining vertices whose lists contain that colour. Thus \(\chi(G)\le\choice(G)\le\paint(G)\), where \(\choice(G)\) is the list chromatic number. Ohba~\cite{ohba} conjectured that \(\choice(G)=\chi(G)\) whenever \(|V(G)|\le2\chi(G)+1\). Noel, Reed and Wu~\cite{nrw} proved this sharp bound. The painting game was introduced independently by Schauz~\cite{schauz} and Zhu~\cite{zhu}. The extra vertex at the offline threshold matters in the painting game. Kim, Kwon, Liu and Zhu~\cite{kklz} proved that, for \(k\ge3\), the complete \(k\)-partite graph with one triple and \(k-1\) pairs has paint number greater than \(k\). Huang, Wong and Zhu~\cite{hwz} proposed that every graph on at most \(2\chi(G)\) vertices has paint number \(\chi(G)\). This is the \emph{online Ohba conjecture}.

\begin{theorem}\label{thm:main}
Every graph \(G\) with \(|V(G)|\le \tfrac98\chi(G)\) satisfies \(\paint(G)=\chi(G)\).
\end{theorem}

Carraher, Loeb, Mahoney, Puleo, Tsai and West explicitly asked whether any absolute coefficient \(c>1\) works~\cite[p.~117]{clm}. Theorem~\ref{thm:main} gives such a coefficient. For comparison, writing \(k=\chi(G)\), Kozik, Micek and Zhu~\cite{kmz} obtained the unrestricted bound \(k+\sqrt{k}\), and Carraher et al.~\cite[Theorem~2.6]{clm} obtained \(k+2\sqrt{k-1}\). Sikora~\cite[Theorem~5.9]{sikora} recently proved equality of the Alon--Tarsi number with \(k\) up to \(k+2\sqrt{2k-2}-2\) vertices, which also implies \(k\)-paintability. These square-root bounds are stronger for some small \(k\). The coefficient \(9/8\) allows the excess \(|V(G)|-k\) to grow linearly in \(k\).

Larger coefficients hold under restrictions on the colour classes. Kozik, Micek and Zhu~\cite{kmz} proved the full \(2k\) bound when the independence number is at most three. For independence number \(m\ge2\), Chang, Chen, Guo and Huang~\cite{ccgh} gave the sufficient bound \(|V(G)|\le c_m k\), where \(c_m=(m^2-m+2)/(m^2-3m+4)\). Their coefficient tends to one as \(m\) grows. Theorem~\ref{thm:main} permits colour classes of arbitrary size.

\paragraph{Two ingredients.}
In the proof of his general upper bound on \(\paint(G)\), Zhu~\cite[Theorem~11]{zhu} chooses a colour class of maximum marked weight and multiplies the weights of marked vertices passed over. Duraj, Gutowski and Kozik~\cite{dgk} also use weight arguments in chip games representing paintability. A different idea appears in the join lemma of Carraher et al.~\cite[Theorem~2.2]{clm}. When adding one independent set to a graph, they reserve one round for the new set and decide when to use it by counting omissions. We reproduce the lemma below. Our strategy uses a reservation for \emph{each} nonsingleton class. The point requiring a further argument is how to divide a class's weight among the vertices left after its reservation. We assign this weight according to their ranks by past omissions and bound the total cost of waiting for the reservation.

\section{Removing the small colour classes}

Write \(H\vee J\) for the join of two vertex-disjoint graphs, obtained by adding every edge between them. Let \(\overline K_t\) denote an independent set of size \(t\).

\begin{lemma}[Carraher et al.~{\cite[Theorem~2.2]{clm}}]\label{lem:join}
Suppose \(H\) is \(q\)-paintable, \(t\ge2\), and \(N=|V(H)|\le tq/(t-1)\). Then \(H\vee\overline K_t\) is \((q+1)\)-paintable.
\end{lemma}
\begin{proof}
Put \(A=V(\overline K_t)\) and \(D=\max\{0,N-q\}\). The hypothesis gives \((t-1)D\le q\). Whenever no vertex of \(H\) is marked, colour every mark in \(A\). Call the remaining rounds \(H\)-rounds. On these rounds simulate a winning \(q\)-token strategy on \(H\), except for one response reserved for \(A\). We may take every response of the simulated strategy to be nonempty. If the simulation passes on every mark, colour one marked vertex and omit it from subsequent simulated moves.

Use the reservation on the first \(H\)-round with a mark in \(A\) for which every omitted, still uncoloured vertex of \(A\) has already been omitted on at least \(D\) \emph{earlier} \(H\)-rounds. Colour all marks in \(A\) on that round. A vertex of \(H\) incurs at most one missed mark outside the simulation, covered by its extra token.

Fix \(v\in A\). Each time \(v\) is marked and passed over before the reservation, some other vertex \(u\in A\) is omitted and has fewer than \(D\) earlier omissions. Charge the round to \(u\). Each such \(u\) receives at most \(D\) charges, so \(v\) has missed at most \((t-1)D\le q\) marks. This also covers every prefix if the reservation is never used. If \(v\) survives the reserved round, it has already been omitted on at least \(D+1\) \(H\)-rounds, including that round. There are at most \(N+1\) \(H\)-rounds altogether, since all except the reserved one colour a vertex of \(H\). Hence such a \(v\) misses at most \(N+1-(D+1)\le q\) marks throughout the game. No vertex can miss \(q+1\) marks.
\end{proof}

Fix an optimal colouring of \(G\). Completing all edges between its \(k\) classes gives a complete \(k\)-partite graph with the same order and chromatic number. Any independent response on this graph is legal on \(G\). We may therefore prove Theorem~\ref{thm:main} for complete multipartite graphs, by induction on \(k\). The empty graph and cliques satisfy the assertion. If a part has size \(2\le t\le9\), deleting it leaves a graph \(H\) of chromatic number \(k-1\) with
\[
 |V(H)|\le \tfrac98 k-t\le\tfrac98(k-1)\le \tfrac{t}{t-1}(k-1).
\]
The induction hypothesis and Lemma~\ref{lem:join} restore the part. It remains to play on a graph in which every nonsingleton part has size at least ten.

Denote the \(s\) singleton parts by their vertices and order the \(r\ge1\) nonsingleton parts \(A_1,\ldots,A_r\) arbitrarily. Set
\[
 a_i=|A_i|,\qquad w_i=a_i-1,\qquad
 M=\sum_{i=1}^r w_i=|V(G)|-k,\qquad x_i=\frac{w_i}{M}.
\]
We will use \(k=s+r\), \(k\ge8M\), \(w_i\ge9\), \(r\le M/9\), and \(\sum_i x_i=1\).

\section{Painter's strategy}\label{sec:strategy}

Call a round \emph{active} if at least one uncoloured original singleton is marked, and \emph{ordinary} otherwise. A \emph{miss} of \(v\) is a round in which \(v\) is marked and left uncoloured. An \emph{omission} of \(v\) is a round in which \(v\) is uncoloured and unmarked. Each \(A_i\) has one reservation for an active round. Call \(A_i\) \emph{pending} until the reservation is used and \emph{served} afterwards. Ignore empty parts. Fix a vertex order to resolve all ties.

\paragraph{Ordinary rounds.}
Each vertex of \(A_i\) starts with score \(\alpha_i=w_i/a_i\). Colour all marks in a part with maximum total marked score. Multiply the score of each marked vertex passed over in \(A_i\) by
\[
 L_i=1+\tfrac23x_i .
\]
This rule applies to pending and served parts alike. An ordinary round always colours at least one vertex.

\paragraph{Active rounds.}
The credit of an uncoloured vertex \(v\) in a pending part is
\[
 c(v)=\#\{\text{active omissions of }v\}
       -\#\{\text{ordinary misses of }v\}.
\]
Count omissions in the current active round before choosing a response. For \(1\le j\le a_i\), define
\[
 F_j(x)=\log\bigl(1+4(1-x)j(j+1)\bigr),\qquad
 g_{ij}=1+\floor{\frac{F_j(x_i)}{\log L_i}} .                    \tag{1}\label{eq:threshold}
\]
All logarithms are natural. In a marked pending part, order the omitted uncoloured vertices \(u_1,\ldots,u_d\) by nondecreasing credit. The part is \emph{eligible} if \(c(u_j)\ge g_{ij}\) for every \(1\le j\le d\). In particular a part with all its remaining vertices marked is eligible.

If some marked pending part is eligible, take the earliest such \(A_i\), spend its reservation, and colour all its marks. Its survivors are precisely \(u_1,\ldots,u_d\). Reset the score of \(u_j\) to
\[
                         \frac{w_i}{j(j+1)}.                      \tag{2}\label{eq:reset}
\]
If there is no such part, colour a marked singleton. These are the only score changes on active rounds.

Each active round colours a different singleton or uses a different reservation, so there are at most \(s+r=k\) active rounds. In particular each singleton misses at most \((s-1)+r=k-1\) marks. If a survivor has credit \(g\) when its score is reset, its active omissions have already paid for all its earlier ordinary misses and for \(g\) further marks. It suffices to bound its subsequent ordinary misses by \(g-1\). Vertices of lower credit receive a larger share of the reset weight in~\eqref{eq:reset}.

\Needspace{8\baselineskip}
\section{Accounting for the two kinds of round}

\begin{lemma}\label{lem:weight}
On any prefix of the game, let \(T_i\) be the total score coloured in \(A_i\) on ordinary rounds, and let \(T_{-i}=\sum_{h\ne i}T_h\). Then \(T_i\le6w_i\) and \(T_{-i}\le6M(1-x_i)\). If \(p_v\) counts the ordinary misses of \(v\) while \(A_i\) is pending, then
\[
 P_i:=\sum_{v\in A_i}p_v
 \ \le\ \frac{a_i\log(1+4(1-x_i))}{\log L_i}.                    \tag{3}\label{eq:ordinary}
\]
A vertex of rank \(j\) at its reset has at most \(g_{ij}-1\) ordinary misses after the reset.
\end{lemma}
\begin{proof}
The initial score in \(A_i\) is \(w_i\). A reset supplies at most \(w_i\) more, since \(\sum_{j=1}^d1/[j(j+1)]=1-1/(d+1)\). We may throw away all old scores at reset. On an ordinary round with selected score \(W\), each other part has marked score at most \(W\). The score increase in \(A_i\) is at most \((2x_i/3)W\), and the total increase across parts is at most \(2W/3\). With \(T=\sum_iT_i\), nonnegativity of the score left after the prefix gives
\[
 T\le2M+\tfrac23 T,\qquad T\le6M,\qquad
 T_i\le2w_i+\tfrac{2x_i}{3}T\le6w_i .
\]
Summing the last inequality over \(h\ne i\) proves the bound on \(T_{-i}\).

Before its reset, a vertex's missed scores are \(\alpha_i,\alpha_i L_i,\ldots,\alpha_iL_i^{p_v-1}\). On an ordinary round passing over \(A_i\), their sum for that round is bounded by the score coloured outside \(A_i\). Summing and then applying convexity gives
\[
 \frac{w_i}{L_i-1}\bigl(L_i^{P_i/a_i}-1\bigr)
 \le \sum_{v\in A_i}\frac{\alpha_i(L_i^{p_v}-1)}{L_i-1}
 \le T_{-i}.
\]
Here the sum includes vertices already coloured in the prefix. Since \((L_i-1)T_{-i}/w_i\le4(1-x_i)\), this is~\eqref{eq:ordinary}. Likewise, \(b\) ordinary misses by a vertex after its rank-\(j\) reset give
\[
 \frac{w_i}{j(j+1)}\,\frac{L_i^b-1}{L_i-1}\le T_{-i}.
\]
Solving for the integer \(b\) gives \(b\le g_{ij}-1\) by~\eqref{eq:threshold}.
\end{proof}

Consider a vertex left uncoloured after a reservation, and fix any later prefix during which it stays uncoloured. Let \(o\) be its number of active omissions up to and including the reset, and \(p\) its number of ordinary misses before it. Eligibility gives \(o-p\ge g_{ij}\). Among at most \(k\) active rounds the vertex can miss at most \(k-o\) marks. By Lemma~\ref{lem:weight}, its total number of misses is at most \((k-o)+p+(g_{ij}-1)\le k-1\). Thus a served vertex is safe. The remaining question is how long a marked vertex can wait while its part is pending.

\begin{lemma}\label{lem:charging}
Fix \(v\in A_i\). Write \(g_j=g_{ij}\), \(a=a_i\), and
\[
 B_i=g_1-1+\sum_{j=2}^{a}\frac{g_j-g_{j-1}}{j}.
\]
On every prefix ending while \(v\) is uncoloured and its part pending, its total number of misses is at most
\[
                         i-1+w_iB_i+P_i.                          \tag{4}\label{eq:pending}
\]
\end{lemma}
\begin{proof}
If \(v\) misses an active mark while its part is eligible, an earlier part uses its reservation. There are at most \(i-1\) such rounds. If \(A_i\) is ineligible, there is a rank \(j\) with \(c(u_j)<g_j\). Each of \(u_1,\ldots,u_j\) then has credit below \(g_j\) \emph{after} the current omission. Charge \(1/j\) to each of these \(j\) vertices. They are distinct from the marked vertex \(v\), and their charges account for one miss of \(v\).

To bound the charge absorbed by one vertex, assign to an omission raising its credit from \(z-1\) to \(z\) the price
\[
 \pi(z)=
 \begin{cases}
  1/\min\{j:1\le j\le a,\ g_j>z\},&\text{if some \(g_j>z\)},\\
  0,&\text{otherwise}.
 \end{cases}
\]
Each charge is at most the price of the corresponding omission. Since the integer thresholds are nondecreasing and \(g_1\ge1\), \(\pi(z)=1\) for \(1\le z<g_1\), and \(\pi(z)=1/j\) for \(g_{j-1}\le z<g_j\) when \(j\ge2\). Thus \(\sum_{z\ge1}\pi(z)=B_i\).

Credits can become negative, and an ordinary miss can force a vertex to cross a level more than once. To count all crossings, let \(\Phi(0)=0\) and \(\Phi(z)-\Phi(z-1)=\pi(z)\) on the integers. We have \(\Phi(z)\le B_i\) for every \(z\), including \(z<0\). Starting from zero credit, the total price of upward steps is the final value of \(\Phi\) plus the total loss of \(\Phi\) on downward steps. Each downward step costs at most one and is an ordinary miss. A vertex \(u\ne v\) can therefore absorb charge at most \(B_i+p_u\) before it is coloured or the prefix ends. Summing over the \(a-1=w_i\) possible witnesses, and adding the \(p_v\) ordinary misses of \(v\) itself, gives~\eqref{eq:pending}.
\end{proof}

\section{The estimate giving 9/8}

The factors \(1/j\) in Lemma~\ref{lem:charging} determine the distribution used here. For \(a\ge1\) let \(J_a\) take values in \(\{1,\ldots,a\}\) with \(\Prb(J_a\ge j)=1/j\) for \(1\le j\le a\), and put \(H_a(x)=\E F_{J_a}(x)\). The probability masses are \(1/j-1/(j+1)\) for \(j<a\) and \(1/a\) at \(a\). Summation by parts in \(B_i\) gives
\[
 B_i=\E\bigl(g_{i,J_{a_i}}-1\bigr)
     \le \frac{H_{a_i}(x_i)}{\log L_i}.                          \tag{5}\label{eq:expect}
\]
The use of \(J_a\) here is only a way of writing a finite weighted sum. Painter makes deterministic choices.

\begin{lemma}\label{lem:constant}
For \(a\ge10\) and \(0\le x\le1\),
\[
 H_a(x)+\frac{a}{a-1}\log(1+4(1-x))\le \frac{26}{5}-\frac{76}{45}x.
\]
\end{lemma}
\begin{proof}
Since \(1+4j(j+1)=(2j+1)^2\), we have \(F_j(0)=2\log(2j+1)\). For \(j\ge2\) use the chord bound for the convex function \(t\mapsto1/t\) on \([j-\tfrac12,j+\tfrac12]\). It gives the telescoping estimate
\begin{align*}
 \frac{F_j(0)-F_{j-1}(0)}{j}
 &=\frac{2}{j}\int_{j-1/2}^{j+1/2}\frac{dt}{t}\\
 &\le\frac1j\left(\frac1{j-1/2}+\frac1{j+1/2}\right)
 =2\left(\frac1{j-1/2}-\frac1{j+1/2}\right).
\end{align*}
Using \(\Prb(J_a\ge j)=1/j\) and summing from \(2\) to \(a\) gives
\[
 H_a(0)\le 2\log3+\frac43-\frac2{a+1/2}.
\]
For \(a\ge10\) we have \((a+1/2)/(a-1)\le7/6\), so \((\log5)/(a-1)\le2/(a+1/2)\). Consequently
\[
 H_a(0)+\frac{a}{a-1}\log5
 \le 2\log3+\frac43+\log5 < \frac{26}{5}.
\]
Here \(\log3<11/10\) and \(\log5<5/3\), as is seen by retaining the terms through degree five and four, respectively, in the exponential series.

For \(b>0\), concavity gives \(\log(1+b(1-x))\le\log(1+b)-bx/(1+b)\). The terms of \(H_a\) have \(b=4j(j+1)\ge8\), and the remaining logarithm has \(b=4\). The total drop from the value at zero is at least \((8/9+4/5)x=(76/45)x\), as claimed.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Let \(m(v)\) count the misses of an uncoloured pending vertex \(v\in A_i\) in any prefix. Write \(x=x_i>0\) and \(a=a_i\). By~\eqref{eq:ordinary}, \eqref{eq:pending} and~\eqref{eq:expect}, and since \(i\le r\le M/9\),
\[
 \frac{m(v)+1}{M}
 \le \frac{1}{9}+\frac{x}{\log(1+2x/3)}
       \left[H_a(x)+\frac{a}{a-1}\log(1+4(1-x))\right].
\]
The inequality \(\log(1+y)\ge2y/(2+y)\) for \(y\ge0\) follows because both sides vanish at zero and the derivative of their difference is \(y^2/[(1+y)(2+y)^2]\). Hence \(x/\log(1+2x/3)\le3/2+x/2\). Applying Lemma~\ref{lem:constant} yields
\begin{align*}
 \frac{m(v)+1}{M}
 &\le \frac19+\left(\frac32+\frac{x}{2}\right)
                  \left(\frac{26}{5}-\frac{76}{45}x\right)\\
 &=\frac19+\frac{39}{5}+\frac{x}{15}-\frac{38x^2}{45}
 \le \frac{359}{45}<8 .
\end{align*}
Since \(k\ge8M\), every pending vertex survives. We have already bounded the misses of served vertices and singleton vertices by \(k-1\). Every round colours at least one vertex. Painter therefore wins with \(k\) tokens, proving the theorem.
\end{proof}

\section{How many universal vertices are needed?}

For a graph \(H\), let \(u(H)\) be the least \(t\ge0\) such that \(\paint(H\vee K_t)=\chi(H)+t\). Its list-colouring counterpart is called the \emph{Ohba number}. Ohba~\cite{ohba} proved it is finite, and Cano et al.~\cite{cano} studied it for complete bipartite graphs. For painting, finiteness was established independently by Kozik, Micek and Zhu~\cite{kmz} and Carraher et al.~\cite{clm}. The following gives the growth rate of the worst case.

\begin{corollary}\label{cor:join}
If \(H\) has \(n\) vertices, then \(u(H)\le\max\{0,8n-9\chi(H)\}\). Moreover, if \(U(n)=\max_{|V(H)|=n}u(H)\), then
\[
                     n-O(\sqrt n)\le U(n)\le8n .
\]
In particular \(U(n)=\Theta(n)\).
\end{corollary}
\begin{proof}
The graph \(H\vee K_t\) has order \(n+t\) and chromatic number \(\chi(H)+t\). The hypothesis of Theorem~\ref{thm:main} for this graph is equivalent to \(t\ge8n-9\chi(H)\), proving the upper bound. Also, once equality of paint number and chromatic number holds, it persists under adjoining one more universal vertex. Colour the new vertex on its first mark and simulate the preceding strategy on the other rounds. Every old vertex has one extra token to cover that one round.

For the lower bound we adapt a list assignment described by Noel, West, Wu and Zhu~\cite[Construction~1.4]{nwwz} and by Kierstead, Salmon and Wang~\cite[Example~2]{ksw}. Take a complete multipartite graph \(H\) with \(r\ge2\) parts of size \(a\ge2\), and assume \(s=(a-2)r-(a-1)\ge0\). Adjoin \(s\) universal vertices. The chromatic number becomes \(k=s+r=(a-1)(r-1)\). Split a palette of \(a(r-1)\) colours into \(a\) disjoint blocks of size \(r-1\). The \(j\)th vertex in each \(a\)-part receives the complement of block \(j\), and each singleton receives any \(k\) colours from the palette. Every list has size \(k\). No colour is common to all vertices of an \(a\)-part, and distinct parts use disjoint colours. A colouring would thus use at least
\[
                       s+2r=a(r-1)+1
\]
colours, one more than the whole palette. Presenting these lists colour by colour defeats Painter. The persistence just proved gives
\[
                         u(H)\ge s+1=ar-2r-a+2 .
\]
For \(a=3\) this is the classical triples-and-singletons obstruction of Enomoto, Ohba, Ota and Sakamoto~\cite{eoos}. Zhu and Zhu~\cite{zz} subsequently classified the bad list assignments for that family.

For any \(n\ge9\) put \(r=a=m=\floor{\sqrt n}\) and adjoin \(n-m^2\) isolated vertices to \(H\) before taking the join. Padding preserves the chromatic number, and Lister can still win on the old induced subgraph. Thus \(U(n)\ge m^2-3m+2\). Since \(n\le m^2+2m\), this is at least \(n-5\sqrt n+2\).
\end{proof}

The conjectured coefficient \(2\) would give \(u(H)\le\max\{0,n-2\chi(H)\}\). Together with the construction above it would imply \(U(n)/n\to1\). In~\eqref{eq:pending}, one marked vertex may have to wait for several different omitted vertices to build up credit before its part can use its reservation. The present estimate pays for each such witness separately. At the conjectured boundary \(k=M\), the same estimate does not fit the token budget.

\paragraph{Provenance.}
Jonathan A. Noel proposed investigating the online Ohba conjecture and requested that this argument be made available for others to take forward. ChatGPT (OpenAI) developed the proposed proof and prepared the manuscript. The argument is offered for independent verification and development.

\end{document}